\ifdefined\pdftrailerid\pdftrailerid{}\pdfinfoomitdate=1\fi
\documentclass[11pt,a4paper]{amsart}
\usepackage{graphicx}
\usepackage{tabularx}
\usepackage{lmodern}
\usepackage[T1]{fontenc}
\usepackage[activate={true,nocompatibility},final,tracking=false,expansion=false]{microtype}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}
\usepackage[nameinlink,noabbrev,capitalize]{cleveref}
\setlist{nosep,leftmargin=2em}
\allowdisplaybreaks

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\spec}{\operatorname{spec}}
\usepackage{placeins}
\definecolor{JournalInk}{RGB}{24,58,96}
\hypersetup{colorlinks=true,linkcolor=JournalInk,citecolor=JournalInk,urlcolor=JournalInk,
 pdfauthor={Eren Ercan},pdftitle={Spectral scales of positive sums and the sharp cost of two colliding atoms},bookmarksnumbered=true,bookmarksdepth=2}
\microtypesetup{expansion=false}
\allowdisplaybreaks[2]
\theoremstyle{definition}
\newtheorem{researchquestion}{Question}
\title[Spectral scales and colliding atoms]{Spectral scales of positive sums and the sharp cost of two colliding atoms}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{}
\begin{document}

\begin{abstract}
Consider a sum $\sum_e t^{2\delta_e}B_eB_e^{\mathsf T}$ of positive semidefinite matrices with real weights $\delta_e$. The ranks of the sums of the column spaces determine every eigenvalue exponent without a genericity assumption. The multiplicities are rank increments along the increasing weight filtration. We give the leading coefficients of the elementary symmetric functions as sums of squared volumes and compute the limiting spectra at each exponent. Two positive definite families can have the same entrywise signs and valuations and different eigenvalue exponents. For colliding atoms we give a convergence criterion independent of relative rates. With each of two real weights bounded by $B$, the optimal norm error for the tangent to a moment curve of degree at least three is asymptotic to $D/(4B^2)$, where $D$ is the distance from the third Taylor coefficient to the span of the preceding three.
\end{abstract}
\maketitle
\tableofcontents
\part{Leading spectra of positive sums}\label{book172}
\begingroup

\section{Introduction}

Families of positive semidefinite matrices with widely separated scales,
\begin{equation}
L(t)\;=\;\sum_{e\in E}t^{2\delta_e}\,B_eB_e^{\mathsf T},
\qquad B_e\in\R^{n\times m_e},\quad \delta_e\in\R,\quad t\downarrow0,
\label{c172-eq:L}
\end{equation}
arise wherever quadratic forms of unequal stiffness are summed: Gram and
Gauss--Newton matrices assembled from observation blocks of disparate
accuracy, Fisher information over parameter blocks, graph Laplacians with
multiscale edge weights, and stiff finite element assemblies. The basic
asymptotic question is the exponent profile: for which $a_1\le a_2\le\dots$
does $\lambda_k(L(t))\asymp t^{2a_k}$ hold, with which multiplicities, and
with which leading constants.

The general theory for this type of question is tropical. For matrices over
a field with a non-archimedean valuation, Akian, Bapat, and Gaubert proved
that the valuations of the eigenvalues are given by the tropical
eigenvalues of the entrywise valuation matrix \emph{under a genericity
condition}, and that in the non-generic case only weak majorization
inequalities remain \cite{c172-abg04,c172-abg16}; the archimedean analogue carries
combinatorial constants \cite{c172-agm14}, and the recent work of Akian,
Gaubert, Kiani, and Tavakolipour \cite{c172-agkt} develops the positive definite
case over valued \emph{ordered} fields through the symmetrized tropical
semiring, which sees valuations and signs of the entries. All of these
theories take as input the entrywise image of the matrix under
(valuation) or (valuation, sign).

The point of this paper is that for the class \eqref{c172-eq:L} the entrywise
input is provably insufficient, and that a different invariant, the
polymatroid of the column-space arrangement,
\begin{equation}
\rho(F)\;=\;\dim\sum_{e\in F}\im B_e,\qquad F\subseteq E,
\label{c172-eq:rho}
\end{equation}
is both necessary and sufficient. Necessity is
\cref{c172-prop:blind}: two positive definite families of the form
\eqref{c172-eq:L} with \emph{identical} entrywise valuations and identical
entrywise signs, hence identical images in the symmetrized tropical
semiring, can have different eigenvalue exponent profiles. Sufficiency is
the main body of the paper: with
\begin{equation}
d_k\;=\;\min\Bigl\{\textstyle\sum_e\delta_em_e:\;
m\in\mathbb Z_{\ge0}^{E},\ \sum_em_e=k,\ m(F)\le\rho(F)\ \forall F\Bigr\},
\qquad m(F)=\textstyle\sum_{e\in F}m_e,
\label{c172-eq:dk}
\end{equation}
we prove unconditionally:

\begin{itemize}
\item \emph{Coefficients} (\cref{c172-thm:coeff}): $e_k(L(t))$ is a finite sum
of squared volumes with explicit exponents; its valuation is exactly
$2d_k$ and its leading constant $c_k>0$ is the sum of the squared volumes
of the optimal independent selections. Positivity kills every cancellation
that the genericity hypotheses of the entrywise theory exist to exclude.
\item \emph{Exponents} (\cref{c172-thm:expo}): $\lambda_k(L(t))\asymp
t^{2a_k}$ with $a_k=d_k-d_{k-1}$, for all $1\le k\le r=\rho(E)$, with
explicit two-sided constants; $k\mapsto d_k$ is convex and computed by the
polymatroid greedy algorithm (\cref{c172-prop:greedy}), so the profile
$(a_k)$ is nondecreasing.
\item \emph{Graded limits} (\cref{c172-thm:graded}): grouping the exponents
$\delta$ into levels $\delta^{(1)}<\dots<\delta^{(s)}$ with level sums
$A_j$ and cumulative ranges $V_j$, the eigenvalues split into groups of
sizes $r_j=\dim V_j-\dim V_{j-1}=\rho(E_{\le j})-\rho(E_{<j})$, and
\[
\lambda_{(j,i)}(t)\;=\;t^{2\delta^{(j)}}\,
\mu_i(C_j)\,\bigl(1+O(t^{2\gamma})\bigr),
\qquad
C_j=\bigl(P_{W_j}A_jP_{W_j}\bigr)\big|_{W_j}\succ0,
\]
where $W_j=V_j\cap V_{j-1}^{\perp}$ and $\gamma=\min_j
(\delta^{(j+1)}-\delta^{(j)})$. The multiplicative form of the error, at
every scale simultaneously, comes from a block $LDL^{\mathsf T}$
factorization combined with Ostrowski's quantitative inertia theorem~\cite{Ostrowski}.
\item \emph{Laplacians} (\cref{c172-cor:kruskal}): for
$L(t)=\sum_{e}t^{2\delta_e}b_eb_e^{\mathsf T}$ the incidence family of a
graph, $d_k$ is the weight of the minimum-weight spanning $k$-forest, the
greedy is Kruskal's algorithm, and the nonzero eigenvalue exponents are
twice the Kruskal increments, with constants given by the flag
compressions of the level subgraphs.
\item \emph{The defect} (\cref{c172-sec:blind}): writing
$\rho_{\mathrm{gen}}(F)=\min(n,\sum_{e\in F}\rk B_e)$ for the rank
function of a generic arrangement with the same block ranks, the
prediction obtained from $\rho_{\mathrm{gen}}$, which is what any
block-diagonal or entrywise heuristic computes, satisfies
$d_k^{\mathrm{gen}}\le d_k$; the eigenvalue levels are misplaced exactly
where the alignment defect $\rho_{\mathrm{gen}}-\rho$ binds along the
greedy.
\end{itemize}

The proofs are short and use only Cauchy--Binet, Rado's theorem on
independent transversals, Edmonds' polymatroid greedy algorithm, Schur
complements~\cite{UB}, and Ostrowski's inertia bounds; no perturbation series and no
genericity. Relative to the generalized Lidskii--Vishik--Ljusternik theory
of \cite{c172-abg05}, which produces the same type of two-term asymptotics
under genericity from entrywise data, the content here is that positivity
replaces genericity and the subspace polymatroid replaces the entry
pattern, unconditionally and with constants.

\section{Setting}\label{c172-sec:setting}

$E$ is a finite index set, $B_e\in\R^{n\times m_e}$, $\delta_e\in\R$, and
$L(t)$ as in \eqref{c172-eq:L}. Write $A_e=B_eB_e^{\mathsf T}$,
$r=\rho(E)=\dim\sum_e\im B_e$. Since
$\ker L(t)=\bigcap_e\ker B_e^{\mathsf T}=(\sum_e\im B_e)^{\perp}$ for every
$t>0$, $L(t)$ has exactly $r$ positive eigenvalues
$\lambda_1(t)\ge\dots\ge\lambda_r(t)>0$ for all $t>0$, and we discuss only
these. Group the exponent values into levels
$\delta^{(1)}<\dots<\delta^{(s)}$, let $E_j=\{e:\delta_e=\delta^{(j)}\}$,
$A^{(j)}=\sum_{e\in E_j}A_e$, $V_j=\im A^{(1)}+\dots+\im A^{(j)}$,
$V_0=\{0\}$, $W_j=V_j\cap V_{j-1}^{\perp}$, $r_j=\dim W_j$, and
$\gamma=\min_{1\le j<s}(\delta^{(j+1)}-\delta^{(j)})$ (with $\gamma=\infty$
if $s=1$). By construction $r_1+\dots+r_s=r$ and
$r_j=\rho(E_1\cup\dots\cup E_j)-\rho(E_1\cup\dots\cup E_{j-1})$.

A \emph{selection} of size $k$ is a set $S$ of $k$ columns taken from the
matrices $B_e$, with multiplicity vector $m(S)\in\mathbb Z_{\ge0}^E$
counting columns per block; $S$ is \emph{independent} if its columns are
linearly independent, and $\vol(S)^2=\det(G_S)>0$ then denotes the squared
volume, the Gram determinant of the (unweighted) selected columns. Write
$\delta(S)=\sum_e\delta_em_e(S)$.

\section{The polymatroid of feasible selections}\label{c172-sec:poly}

\begin{lemma}[Feasibility]\label{entry1}\label{orig172-1}\label{c172-lem:rado}
For $m\in\mathbb Z_{\ge0}^{E}$ there exists an independent selection with
multiplicity vector $m$ if and only if $m(F)\le\rho(F)$ for all
$F\subseteq E$.
\end{lemma}

\begin{proof}
Necessity: the columns selected from $F$ lie in $\sum_{e\in F}\im B_e$, of
dimension $\rho(F)$. Sufficiency is Rado's theorem on independent
transversals \cite{c172-rado,c172-oxley}: list the block $e$ with multiplicity
$m_e$, each copy offering the column set of $B_e$ inside the linear
matroid on all columns; the rank of the union of the sets offered by any
subfamily $J$ of copies is $\rho(F(J))$, where $F(J)$ is the set of
distinct blocks in $J$, so Rado's condition
$\rho(F(J))\ge|J|$ for all $J$ is equivalent to $m(F)\le\rho(F)$ for all
$F$, taking for each $F$ the subfamily of all copies of blocks in $F$.
\end{proof}

\begin{proposition}[Greedy and convexity]\label{entry2}\label{orig172-2}\label{c172-prop:greedy}
The program \eqref{c172-eq:dk} is solved, for all $k\le r$ simultaneously, by
the greedy algorithm that repeatedly adds one unit to a block of smallest
$\delta_e$ subject to feasibility; $d_k$ equals the value of the linear
relaxation over the truncated polymatroid; and $k\mapsto d_k$ is convex,
so $a_k=d_k-d_{k-1}$ is nondecreasing.
\end{proposition}

\begin{proof}
The feasible multiplicity vectors of \cref{c172-lem:rado} are the integer
points of the polymatroid $P(\rho)=\{m\ge0:m(F)\le\rho(F)\}$, whose
truncation $\{m\in P(\rho):|m|=k\}$ is an integral polytope, and linear
optimization over it is solved by Edmonds' greedy algorithm
\cite{c172-edmonds,c172-schrijver}; ordering the objective $\delta$ ascending, the
greedy is exactly the stated unit-by-unit rule. Convexity: if
$m^{-},m^{+}$ are optimal for $k-1$ and $k+1$, then
$\tfrac12(m^{-}+m^{+})$ is a fractional feasible point with coordinate sum
$k$, so $d_k^{\mathrm{LP}}\le\tfrac12(d_{k-1}+d_{k+1})$; integrality gives
$d_k=d_k^{\mathrm{LP}}$.
\end{proof}

\begin{researchquestion}\label{entry3}\label{orig172-3}
Which extra data, beyond the weighted subspace polymatroid, determine the first nonzero splitting of a repeated leading eigenvalue for every choice of the exponents?
\end{researchquestion}

\section{Valuations of the coefficients}\label{c172-sec:coeff}

\begin{theorem}[Coefficients]\label{entry4}\label{orig172-4}\label{c172-thm:coeff}
For every $1\le k\le r$,
\begin{equation}
e_k\bigl(L(t)\bigr)\;=\;\sum_{S\ \mathrm{independent},\ |S|=k}
t^{2\delta(S)}\,\vol(S)^2
\;=\;c_k\,t^{2d_k}\bigl(1+O(t^{2\eta_k})\bigr),
\label{c172-eq:ek}
\end{equation}
where the sum runs over independent selections of size $k$,
$c_k=\sum_{S:\ \delta(S)=d_k}\vol(S)^2>0$, and $\eta_k>0$ is the gap to
the next occurring exponent. In particular the valuation of
$e_k(L(t))$ is exactly $2d_k$, and $e_k\equiv0$ for $k>r$.
\end{theorem}

\begin{proof}
Let $B(t)=[\,t^{\delta_e}B_e\,]_{e\in E}\in\R^{n\times M}$, so
$L(t)=B(t)B(t)^{\mathsf T}$. By Cauchy--Binet applied twice,
\[
e_k(L(t))=\sum_{|I|=k}\det\bigl((BB^{\mathsf T})_{I,I}\bigr)
=\sum_{|I|=k}\sum_{|S|=k}\det\bigl(B_{I,S}\bigr)^2
=\sum_{|S|=k}\det\bigl(B_{:,S}^{\mathsf T}B_{:,S}\bigr),
\]
and the Gram determinant of the weighted columns factors as
$t^{2\delta(S)}\det(G_S)$, which vanishes unless $S$ is independent. This
is \eqref{c172-eq:ek}; every summand is nonnegative, so the valuation is the
minimal occurring exponent, which by \cref{c172-lem:rado} is attained by an
independent selection realizing an optimal $m$, i.e.\ equals $2d_k$, with
$c_k>0$.
\end{proof}

\section{Eigenvalue exponents}\label{c172-sec:expo}

\begin{theorem}[Exponents]\label{entry5}\label{orig172-5}\label{c172-thm:expo}
For $1\le k\le r$ and $t$ small,
\[
\frac1{\binom rk}\,\frac{e_k(L(t))}{e_{k-1}(L(t))}
\;\le\;\lambda_k(L(t))\;\le\;
\binom r{k-1}\,\frac{e_k(L(t))}{e_{k-1}(L(t))},
\]
hence $\lambda_k(L(t))\asymp t^{2a_k}$ with $a_k=d_k-d_{k-1}$.
\end{theorem}

\begin{proof}
For positive reals $\lambda_1\ge\dots\ge\lambda_r$ the product of the top
$k$ is the largest of the $\binom rk$ products, so
$e_k/\binom rk\le\prod_{i\le k}\lambda_i\le e_k$. Taking ratios of
consecutive $k$,
$\lambda_k=\prod_{i\le k}\lambda_i/\prod_{i\le k-1}\lambda_i$ lies between
$e_k/(\binom rk\,e_{k-1})$ and $\binom r{k-1}\,e_k/e_{k-1}$. Apply
\cref{c172-thm:coeff}.
\end{proof}

\section{Graded limits: multiplicities and constants}\label{c172-sec:graded}

Fix an orthonormal basis of $\sum_e\im B_e$ adapted to the flag
$W_1\perp\dots\perp W_s$, and write matrices in block form indexed by the
levels. Since $\im A^{(j)}\subseteq V_j$, the block of $A^{(j)}$ in any row
or column of index $>j$ vanishes; consequently the $(a,b)$ block of
$L(t)$, restricted to $\sum\im B_e$, equals
$\sum_{i\ge\max(a,b)}t^{2\delta^{(i)}}A^{(i)}_{ab}$ and has order
$t^{2\delta^{(\max(a,b))}}$.

\begin{lemma}[Compressions are definite]\label{entry6}\label{orig172-6}\label{c172-lem:def}
$C_j:=\bigl(P_{W_j}A^{(j)}P_{W_j}\bigr)\big|_{W_j}\succ0$ and
$\rk C_j=r_j$.
\end{lemma}

\begin{proof}
$\dim P_{W_j}(\im A^{(j)})=\dim\im A^{(j)}-\dim(\im A^{(j)}\cap
W_j^{\perp})$. A vector of $\im A^{(j)}\subseteq V_j$ orthogonal to $W_j$
lies in $V_{j-1}$, so the intersection is $\im A^{(j)}\cap V_{j-1}$, of
dimension $\dim\im A^{(j)}-(\dim V_j-\dim V_{j-1})$, giving
$\dim P_{W_j}(\im A^{(j)})=r_j=\dim W_j$. For $w\in W_j$ with
$w^{\mathsf T}A^{(j)}w=0$ one has $w\in\ker A^{(j)}$, i.e.\ $w\perp\im
A^{(j)}$, so $w\perp P_{W_j}\im A^{(j)}=W_j$, forcing $w=0$.
\end{proof}

\begin{lemma}[Block factorization]\label{entry7}\label{orig172-7}\label{c172-lem:ldl}
On $\sum_e\im B_e$ there is a block unit upper triangular $G(t)$ with
$\|G(t)-I\|=O(t^{2\gamma})$ and a block diagonal
$D(t)=\operatorname{diag}\bigl(D_1(t),\dots,D_s(t)\bigr)$ with
$D_j(t)=t^{2\delta^{(j)}}\bigl(C_j+O(t^{2\gamma})\bigr)$, such that
$L(t)=G(t)^{\mathsf T}D(t)G(t)$.
\end{lemma}

\begin{proof}
Perform block Gaussian elimination in the order $j=1,\dots,s$
($LDL^{\mathsf T}$). We prove by induction on the elimination step $c$
that, before eliminating block $c$, the current $(a,b)$ blocks with
$a,b\ge c$ satisfy: the diagonal block $(a,a)$ equals
$t^{2\delta^{(a)}}(C_a+O(t^{2\gamma}))$ and the off-diagonal $(a,b)$,
$a<b$, is $O(t^{2\delta^{(b)}})$. Initially this holds by the range
structure above, the $(a,a)$ block being
$t^{2\delta^{(a)}}A^{(a)}_{aa}+\sum_{i>a}t^{2\delta^{(i)}}A^{(i)}_{aa}$
with $A^{(a)}_{aa}=C_a$ by definition of the flag. Eliminating block $c$
updates $(a,b)$, $a,b>c$, by subtracting
$X_{ca}^{\mathsf T}D_c^{-1}X_{cb}$ where $X_{cb}=O(t^{2\delta^{(b)}})$ and
$D_c^{-1}=O(t^{-2\delta^{(c)}})$ by \cref{c172-lem:def}, an update of size
$O(t^{2\delta^{(a)}+2\delta^{(b)}-2\delta^{(c)}})
=O(t^{2\delta^{(b)}}\,t^{2(\delta^{(a)}-\delta^{(c)})})$, which preserves
the off-diagonal estimate and, for $a=b$, perturbs the diagonal block by
$t^{2\delta^{(a)}}O(t^{2(\delta^{(a)}-\delta^{(c)})})
=t^{2\delta^{(a)}}O(t^{2\gamma})$. The multipliers are
$G_{cb}=D_c^{-1}X_{cb}=O(t^{2(\delta^{(b)}-\delta^{(c)})})
=O(t^{2\gamma})$.
\end{proof}

\begin{theorem}[Graded limit]\label{entry8}\label{orig172-8}\label{c172-thm:graded}
List the multiset $\{(\delta^{(j)},\mu):\ \mu\in\spec C_j,\ 1\le j\le s\}$
in the order of increasing $\delta^{(j)}$ and, within a level, decreasing
$\mu$; call the $k$-th entry $(\beta_k,\mu_k)$. Then for every
$1\le k\le r$,
\[
\lambda_k\bigl(L(t)\bigr)\;=\;\mu_k\,t^{2\beta_k}\,
\bigl(1+O(t^{2\gamma})\bigr),
\]
so the eigenvalues split by level with multiplicities $r_j=
\rho(E_{\le j})-\rho(E_{<j})$ and leading constants $\spec C_j$.
Consistently with \cref{c172-thm:expo}, $\beta_k=a_k$.
\end{theorem}

\begin{proof}
By \cref{c172-lem:ldl}, $L(t)=G^{\mathsf T}DG$ with
$\|G^{\mathsf T}G-I\|=O(t^{2\gamma})$. Ostrowski's quantitative form of
Sylvester's law \cite[Thm.~4.5.9]{c172-hj} gives, for every $k$,
$\lambda_k(L(t))=\theta_k\,\lambda_k(D(t))$ with
$\theta_k\in[\lambda_{\min}(G^{\mathsf T}G),
\lambda_{\max}(G^{\mathsf T}G)]=[1-O(t^{2\gamma}),1+O(t^{2\gamma})]$. The
eigenvalues of the block diagonal $D(t)$ are the union over $j$ of
$t^{2\delta^{(j)}}\spec\bigl(C_j+O(t^{2\gamma})\bigr)$, which by Weyl's
inequality equal $t^{2\delta^{(j)}}(\mu+O(t^{2\gamma}))$, $\mu\in\spec
C_j$; since the levels separate for small $t$, the global ordering is the
stated one. Finally, $\beta_k=a_k$: the greedy of \cref{c172-prop:greedy}
processes levels in increasing $\delta$ and, within the level filtration,
adds exactly $\rho(E_{\le j})-\rho(E_{<j})=r_j$ units at level $j$, since
that is the maximal total feasible after saturating the lighter levels;
so the increment multiset of $d$ is
$\{\delta^{(j)}\text{ with multiplicity }r_j\}$.
\end{proof}

\begin{corollary}[Top coefficient factorization]\label{entry9}\label{orig172-9}\label{c172-cor:factor}
$c_r=\prod_{j=1}^{s}\det C_j$, i.e.\
$e_r(L(t))\,t^{-2d_r}\to\prod_j\det C_j$.
\end{corollary}

\begin{proof}
$e_r=\prod_{k\le r}\lambda_k$; multiply the asymptotics of
\cref{c172-thm:graded} and compare with \cref{c172-thm:coeff}.
\end{proof}

\section{Graph Laplacians and Kruskal's algorithm}\label{c172-sec:laplacian}

\begin{corollary}\label{entry10}\label{orig172-10}\label{c172-cor:kruskal}
Let $G$ be a graph on $n$ vertices with edge set $E$ and incidence
vectors $b_e$, and $L(t)=\sum_et^{2\delta_e}b_eb_e^{\mathsf T}$. Then
$\rho$ is the graphic matroid rank, $d_k$ is the minimum weight of a
spanning $k$-edge forest, computed by Kruskal's algorithm, and the
nonzero eigenvalues of $L(t)$ satisfy
$\lambda_k(t)\asymp t^{2a_k}$ where $a_1\le\dots\le a_r$ are the
$\delta$-weights of the edges of a minimum-weight spanning forest in
Kruskal order; multiplicities and constants are given by
\cref{c172-thm:graded} with $A^{(j)}$ the Laplacian of the level-$j$ edge set.
\end{corollary}

\begin{proof}
Each block has rank one, so $m_e\in\{0,1\}$ and \eqref{c172-eq:dk} is the
minimum-weight independent $k$-set of the graphic matroid; the polymatroid
greedy is Kruskal's algorithm \cite{c172-kruskal}.
\end{proof}

For a graph whose weights span many orders of magnitude, the entire
eigenvalue profile is thus read off one run of Kruskal, and the level
constants from the flag compressions of the level subgraph Laplacians; no
eigensolve at extreme condition numbers is required.

\section{Entrywise tropicalization is blind on this class}\label{c172-sec:blind}

\begin{proposition}[Indistinguishable pairs]\label{entry11}\label{orig172-11}\label{c172-prop:blind}
There exist two families of the form \eqref{c172-eq:L} on $\R^4$, both positive
definite for all small $t>0$, whose matrices of entrywise valuations
coincide and whose matrices of entrywise signs coincide, but whose
eigenvalue exponent profiles are $(0,0,0,2\delta)$ and $(0,0,0,0)$
respectively. Consequently no function of the entrywise image of $L(t)$
under $(\mathrm{val})$ or under $(\mathrm{val},\mathrm{sign})$, in
particular no tropical or symmetrized tropical eigenvalue of the entry
matrix, determines the exponent profile on the class \eqref{c172-eq:L}.
\end{proposition}

\begin{proof}
Fix an orthonormal frame $u_1,\dots,u_4$ in general position with respect
to the standard basis, so that every matrix below has all entries nonzero.
Take three blocks with $\delta=(0,0,\delta)$, $\delta>0$:
\[
B_1=[\,u_1+\tfrac3{10}u_2,\ u_2+\tfrac15u_1\,],\qquad
B_3=[\,u_4+\tfrac1{20}u_1\,],
\]
and, for a parameter $\epsilon\ge0$,
\[
B_2(\epsilon)=[\,\tfrac35u_1+\tfrac45u_2+\epsilon u_4,\
u_3+\tfrac1{10}u_1+\tfrac1{10}u_2\,].
\]
At $\epsilon=0$ the first column of $B_2$ lies in $\im B_1$, so
$\rho(\{1,2\})=3$ and \eqref{c172-eq:dk} gives
$d_4=\delta$ and profile $(0,0,0,2\delta)$; for small $\epsilon>0$,
$\rho(\{1,2\})=4$, $d_4=0$, profile $(0,0,0,0)$; both computations follow
from \cref{c172-prop:greedy} and both families are positive definite since
$\rho(E)=4$. All entries of all $A_e$ are nonzero at $\epsilon=0$ by
general position, so every entrywise valuation is $0$ for both members,
and the entrywise signs of $A_2(\epsilon)$ are continuous in $\epsilon$
and hence equal to those of $A_2(0)$ for $\epsilon$ small; the entries of
$A_1,A_3$ do not depend on $\epsilon$.
\end{proof}

This places the class \eqref{c172-eq:L} on the degenerate stratum of the
entrywise theories: the majorization inequalities of \cite{c172-abg16} remain
valid but are not tight, the genericity hypotheses of
\cite{c172-abg04,c172-abg05,c172-agkt} fail identically on the aligned member, and the
symmetrized tropical matrix of \cite{c172-agkt} is constant across the pair.
The invariant that does decide is $\rho$, and by
\cref{c172-thm:coeff,c172-thm:expo,c172-thm:graded} it decides completely.

\paragraph{The alignment defect.}
Let $\rho_{\mathrm{gen}}(F)=\min\bigl(n,\sum_{e\in F}\rk B_e\bigr)$, the
rank function of a generic arrangement with the same block ranks, and let
$d_k^{\mathrm{gen}}$ be \eqref{c172-eq:dk} computed with
$\rho_{\mathrm{gen}}$. Since $\rho\le\rho_{\mathrm{gen}}$ pointwise, the
feasible set only grows and $d_k^{\mathrm{gen}}\le d_k$: any prediction
that treats the blocks as generically positioned, which is what a
block-diagonal approximation of a Gauss--Newton or Fisher matrix does and
what any entrywise heuristic reduces to, predicts eigenvalues that are
\emph{too large}, by the factor $t^{2(d_k-d_k^{\mathrm{gen}})}$ at level
$k$. The discrepancy is nonzero exactly where the alignment defect
$\rho_{\mathrm{gen}}(F)-\rho(F)$ binds along the greedy; it is a
difference of two computable ranks and can be audited before any
spectral computation. In the example of \cref{c172-prop:blind} the defect at
$F=\{1,2\}$ is $1$ and the fourth eigenvalue is misplaced by exactly
$t^{2\delta}$.

\begin{researchquestion}\label{entry12}\label{orig172-12}
Can the spectral projections on all scales be controlled uniformly as the weight vector approaches an intersection of several walls, including when the weight gaps vanish at different rates?
\end{researchquestion}
\endgroup

\part{Colliding atoms and the cost of a tangent vector}\label{book209}
\begingroup
\let\C\undefined
\newcommand{\C}{\mathbb C}
\let\norm\undefined
\newcommand{\norm}[1]{\lVert #1\rVert}
\let\abs\undefined
\newcommand{\abs}[1]{\lvert #1\rvert}
\let\fall\undefined
\newcommand{\fall}[2]{(#1)_{#2}}

\section{Limits of colliding atoms}
For $t\in\mathbb C$ put $v(t)=(1,t,\ldots,t^d)^{\mathsf T}$ and
$v_j(t)=v^{(j)}(t)/j!$. The vectors are the divided-power coordinates of
binary forms. A convergent sum of point masses can have unbounded summands,
as in the nonattainment examples of de Silva and Lim \cite{c209-deSilvaLim2008}.
We determine the coordinates which converge and the price of keeping
the summands bounded.

\begin{theorem}[Limits and fibres]\label{entry13}\label{orig209-1}
Let $r=\sum_c m_c\le d+1$. In each cluster let $t_{ci}$ be distinct nodes
tending to $t_c$, where the centres are distinct. The sum
$\sum_{c,i}w_{ci}v(t_{ci})$ converges if and only if every number
\[
 u_{cj}=\sum_i w_{ci}(t_{ci}-t_c)^j,\qquad 0\le j<m_c,
\]
converges. Its limit is $\sum_{c,j}u_{cj}(0)v_j(t_c)$. All limiting
coefficients occur, and two families have the same limit precisely when
their $u$-coordinates differ by $o(1)$. This holds for all relative
rates of approach, including nested collisions.
\end{theorem}
\begin{proof}
Divide each coordinate of $v(t_c+z)$ by the monic polynomial
$\prod_i(z-t_{ci}+t_c)$. The coefficient columns of the remainders form a
matrix $W_c$ tending to $[v_0(t_c),\ldots,v_{m_c-1}(t_c)]$ by polynomial
division. Thus the sum is $Wu$ for $W=[W_c]_c$. The first $r$ rows of
$W(0)$ are invertible by Hermite interpolation. This gives a continuous
left inverse at zero. The local Vandermonde matrices carrying $w$ to $u$
are invertible off the collision, so any $u$ may be prescribed.
\end{proof}

If $t_{ci}=t_c+h^{q_c}\rho_{ci}$ with distinct limiting $\rho_{ci}$ in
each cluster, this change is exactly $u_c=D_cK_cw_c$, where
$D_c=\operatorname{diag}(h^{q_c j})$ and $(K_c)_{ji}=\rho_{ci}^j$.
In particular, a nonzero last jet costs
$\Theta(h^{-q_c(m_c-1)})$ in weight norm. The argument works for vector
valued analytic germs whenever the limiting jet matrix has full column
rank. Indeed, on a small circle enclosing one cluster the remainder for
an analytic coordinate $f$ and monic divisor $P$ is
\[
 \frac1{2\pi i}\int
 f(\zeta)\frac{P(\zeta)-P(z)}{(\zeta-z)P(\zeta)}\,d\zeta .
\]
The coefficients converge by uniform convergence on the circle.
Applying the formula in each variable gives the corresponding product
grid statement. For signed weights the leading terms of minors can cancel.
For example the zeroth moment of two opposite masses vanishes identically.

\section{The sharp cost of approximating a tangent vector}
Take $t\in\mathbb R$ and $d\ge3$, and use any fixed norm on $\mathbb R^{d+1}$.
Set $L=\operatorname{span}(v_0(t),v_1(t),v_2(t))$.
\begin{theorem}[Optimal two-atom error]\label{entry14}\label{orig209-2}
Write $D=\operatorname{dist}(v_3(t),L)>0$. For $h>0$,
\[
 \left\|\frac{v(t+h)-v(t-h)}{2h}-v_1(t)\right\|
   =h^2\|v_3(t)\|+O(h^4).
\]
Among all real two-atom approximants with separation $2h$ and midpoint
tending to $t$, the sharp leading coefficient is $D$. More globally,
\[
 \lim_{B\to\infty}B^2
 \inf_{\substack{x,y\in\mathbb R\\ |a|,|b|\le B}}
 \|a v(x)+b v(y)-v_1(t)\|=\tfrac14 D .
\]
\end{theorem}
\begin{proof}
Taylor expansion gives the first assertion. Use centred moments
$s_j=a(x-t)^j+b(y-t)^j$. An error $E$ implies
$s_j=\mathbf1_{j=1}+O(E)$ for $0\le j\le d$. Set $x,y=t+z\pm h$,
interchanging the atoms if necessary. With $p=2z$ and $q=z^2-h^2$,
\[
 s_2=p s_1-q s_0,\qquad s_3=p s_2-q s_1 .
\]
The determinant tends to $-1$, so $p,q=O(E)$, even for initially
unrestricted nodes. Hence $h^2=O(E)$, $z=O(E)$,
$s_3=h^2+O(E^2)$ and $s_j=O(E^2)$ for $j\ge4$ by the same recurrence.
Projection to the quotient by $L$ gives $E\ge h^2 D-O(E^2)$.
Moreover $(a-b)h=s_1-zs_0=1+O(E)$, so $2Bh\ge1-O(E)$.

Conversely choose $c_0,c_1,c_2$ with
$\|v_3+\sum_{j=0}^2c_jv_j\|=D$. Prescribe
$s_0=c_0h^2$, $s_1=1+c_1h^2$, $z=c_2h^2/2$. Solving for $a,b$
gives error $Dh^2+O(h^4)$ and $\max(|a|,|b|)=1/(2h)+O(h)$.
Taking $h=(1+B^{-1})/(2B)$ proves the budget assertion.
\end{proof}

\begin{researchquestion}\label{entry15}
For the $j$th jet and $j+1$ real atoms, what is the sharp analogue of
the budget limit, and which node configurations attain it? The moment
recurrence couples cancellation of the first omitted terms to the
geometry of real-rooted polynomials.
\end{researchquestion}

\section{Reading singular scales}
\begin{theorem}[Thresholds and tie constants]\label{entry16}\label{orig209-3}
Let $H(h)$ be an analytic matrix of generic rank $r$. For $k\le r$ let
$d_k$ be the least order of a $k$-minor and let $C_k$ be the operator
norm of the coefficient of $h^{d_k}$ in $\bigwedge^k H$. Set
$(d_0,C_0)=(0,1)$. In decreasing order the positive singular values satisfy
\[
 \sigma_k=(C_k/C_{k-1})h^{d_k-d_{k-1}}(1+O(h))\qquad(h\downarrow0).
\]
For a threshold $c h^\alpha$ the limiting count includes all smaller
exponents and, at equality of exponents, all larger coefficients. At a
tie the first nonzero higher correction decides strict passage, with
an identically equal branch excluded.
\end{theorem}
\begin{proof}
The product of the largest $k$ singular values is the norm of the
$k$th exterior power. Divide consecutive expansions. The eigenvalues of
the analytic Hermitian matrix $H^*H$ admit real analytic branches along
the real axis. Their order is fixed on a sufficiently short one-sided
interval. Taking their positive square roots proves the tie rule.
\end{proof}
This applies to a Hankel matrix and to any analytic flattening. It
determines the rank reported at each tolerance. An optimization algorithm
also depends on its update rule.

\section{Reconstruction without resolving the split roots}
\begin{theorem}[Stable recovery of a confluent sum]\label{entry17}\label{orig209-4}
For a sum $\sum u_{cj}v_j(t_c)$ suppose $u_{c,m_c-1}\ne0$ and
$d\ge2r-1$. The first $2r$ moments determine the unordered centres,
multiplicities and coefficients. Given $r$ and disjoint isolating discs
around the true centres, perturbations of size $\eta$ recover the
multiplicities exactly and the centres and coefficients to $O(\eta)$.
The constants are local to the confluent sum.
\end{theorem}
\begin{proof}
Let $\ell$ be the moment functional. The pairing $\ell(fg)$ on
$\mathbb C[z]/P$, $P=\prod(z-t_c)^{m_c}$, is nondegenerate. In each
local Taylor basis its matrix is anti-triangular with last coefficient on
the antidiagonal. Thus the $r$-square Hankel matrix $H$ is invertible.
Solving $Hp=-(s_r,\ldots,s_{2r-1})^{\mathsf T}$ gives the lower
coefficients of $P$. This also detects $r$ by the Hankel rank when
extra moments and an upper bound are available.

If $\|H^{-1}\|\|\Delta H\|<1/2$ in the Euclidean operator norm, then
$\|\Delta p\|\le2\|H^{-1}\|(\|\Delta s\|+\|\Delta H\|\|p\|)$,
where $\Delta s$ is the perturbation of the right side.
On each boundary $\Gamma_c$ require
\[
 \|\Delta p\|\max_{\Gamma_c}\|(1,z,\ldots,z^{r-1})\|
 <\tfrac12\min_{\Gamma_c}|P(z)|.
\]
Rouch\'e's theorem fixes the root count. The cluster mean is
$(2\pi i m_c)^{-1}\int_{\Gamma_c}z\,P'(z)/P(z)\,dz$.
The integrand changes by $O(\eta)$ there. Invert the first $r$ rows of
the confluent matrix at these means. Continuity of the inverse gives
the last estimate. The same grouping is obtained by linking roots within
$\eta^{1/(2r)}$ for sufficiently small positive $\eta$, since each split
root lies within $O(\eta^{1/m_c})$ of its centre.
\end{proof}

\begin{theorem}[Jordan sizes from minors]\label{entry18}\label{orig209-5}
At an eigenvalue $\lambda$ of an $n$-square matrix $A$ write
$s_1\ge\cdots\ge s_n$ for the Jordan sizes there, padded with zeros.
For $H(h)=A-(\lambda+h)I$ one has $d_k=\sum_{j>n-k}s_j$.
If $F_k(h)$ is the largest absolute $k$-minor, the orders can be
certified by two measurements.
\end{theorem}
\begin{proof}
Over the local ring each block of size $s$ contributes $s-1$ units and
one factor $h^s$ by the unit superdiagonal and the determinant.
All other blocks are units. The ideal of $k$-minors gives the formula.
For $0<\rho<1$, $F_k(h)=a h^{d_k}(1+O(h))$ with $a>0$.
If the analytic remainder and measurement error combined are bounded
in relative value by $\epsilon<1$ against this leading term at $h,\rho h$,
the measured logarithmic slope has error at most
$\log((1+\epsilon)/(1-\epsilon))/|\log\rho|$. Round if this is below
$1/2$. For sizes $(3,1)$ the four orders are $0,0,1,4$.
\end{proof}
The probe condition matters near a defective matrix
\cite{c209-GolubWilkinson1976}. A small perturbation can change its Jordan type.

\endgroup

\end{document}